\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage[a4paper,margin=26mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Two Synchronous Sends, One Common Deterministic Output: A Dichotomy for Broadcast-Free Information-Theoretic MPC},
  pdfauthor={Peiwei Wu, Qian Peng},
  pdfsubject={Two-round multiparty computation with guaranteed output delivery}
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\theoremstyle{plain}
\newtheorem{lemma}{Lemma}
\title{Two Synchronous Sends,\\One Common Deterministic Output:\\[.35em]
  \large A Dichotomy for Broadcast-Free Information-Theoretic MPC}
\author{Peiwei Wu, Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
We characterize the fixed finite deterministic functions for which two synchronous point-to-point sends without broadcast suffice to guarantee delivery of a common output.
Channels are private and authenticated. A static malicious adversary may corrupt up to \(t\) of \(n\) parties and rush in both rounds.
We consider information-theoretic security: perfect for \(n>3t\), statistical for \(n>2t\).
Two or more possible faults rule out every nonconstant table.
With one possible fault, four parties can compute four-bit AND statistically but not perfectly: perfect security permits exactly the essentially unary tables.
The same test B, based on common refinement and pasting, characterizes statistical security at four parties and perfect security at six.
At five, perfect security holds exactly when each party's nonconstant rows induce the same partition and avoid all its constant-row outputs.
Both tests run in polynomial time on the explicit table.
With one fault, perfect security permits all tables from seven parties onward; statistical security permits only constants at three and all tables from five onward.
We give matching protocols and explicit error bounds. Exhaustive checks identify 176 statistically feasible Boolean tables on four bits.
Unanimous abort, even with identification, leaves the classification unchanged, whereas selective abort strictly enlarges every restricted class.
\end{abstract}

\pdfbookmark[1]{The characterization}{characterization}
\begin{theorem}[Two-round characterization]\label{thm:classification}
For a fixed finite deterministic common-output table, the following conditions are necessary and sufficient for two-round broadcast-free multiparty computation (MPC) with guaranteed output delivery (GOD) in the model below. Each column applies only in its indicated range.
\begin{center}
\setlength{\tabcolsep}{12pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}lcc@{}}
\toprule
Parameters & Perfect, \(n>3t\) & Statistical, \(n>2t\) \\
\midrule
\(t=0\) & all & all \\
\(t\ge 2\) & C & C \\
\addlinespace[2pt]
\(t=1,\ n=3\) & outside range & C \\
\(t=1,\ n=4\) & U & B \\
\(t=1,\ n=5\) & E & all \\
\(t=1,\ n=6\) & B & all \\
\(t=1,\ n\ge7\) & all & all \\
\bottomrule
\end{tabular}
\end{center}
Here C means constant, U means at most one essential coordinate, and ``all'' means all tables at that parameter pair. For \(t>0\), the \emph{statistical} boundary \(n=2t+1\) always gives C. The \emph{perfect} boundary \(n=3t+1\) gives U for one fault and C otherwise.
\end{theorem}

\noindent
The test for statistical security at \((n,t)=(4,1)\) is B. For perfect security the test is E at \((5,1)\) and again B at \((6,1)\).
A row of \(i\) fixes its input and ranges over the other inputs. A row refines another if it never merges two columns distinguished by the other.
\begin{description}
\item[B.] Whenever two rows of \(i\) have no common refining row \emph{of that same party}, for \emph{each} \(j\ne i\) there must be a cut of \(X_i\) separating them, with disjoint output images on its sides, across which any two rows of \(j\) can be pasted into another row of \(j\).
\item[E.] At each party all nonconstant rows induce the same partition, and no constant-row output occurs in any nonconstant row of that party.
\end{description}

Statistical GOD was known for all tables from five parties with one fault~\cite{IKP10} and for linear functions at four~\cite{IKKP15}; selective abort~\cite{IKP10,ACGJ19} is not GOD.
For perfect security, the replies a faulty party can read force E and B at five and six parties (Section~\ref{sec:3}). The matching protocol (Section~\ref{sec:4}) needs no restriction from seven onward.
At four, even with statistical error, two queries can force a common refinement (Section~\ref{sec:5.1}). B supplies it (Section~\ref{sec:7}). Section~\ref{sec:6} reproves the known statistical range.
Sections~\ref{sec:3} and~\ref{sec:8} relate the tests to protocol labels. Section~\ref{sec:9} quantifies the gap and treats exact agreement and abort.

\paragraph{Error bounds.}
Nonconstant tables incur error at least \(1/5\) at \((n,t)=(3,1)\) and at least \(1/(3n+3)\) for \(t\ge2\) in the stated ranges. Failure of B at \((4,1)\) forces \(\epsilon>1/(192M^4q^2)\), with \(M,q\) as in Section~\ref{sec:9.1}. With one fault the one-symbol statistical protocols have joint error \(\epsilon\le 30\cdot 2^{-s}\) at four parties under B and \(\epsilon\le(n-1)(n-2)2^{-s}\) at five or more, for \(s\)-bit checks.

\pdfbookmark[1]{Model and scope}{model}
\section*{Model and scope}
Communication is synchronous. We consider perfect security for \(n>3t\) and statistical security for \(n>2t\). The number of parties is fixed and positive, the alphabets finite and nonempty, and the table fixed:
\(f:\prod_i X_i\to Y\). Here \(X_{-i}=\prod_{k\ne i}X_k\) and \(x_{-i}\) omits coordinate \(i\). Communication and local computation need not be polynomial in the succinct circuit size. The table, alphabets, parameters and identities are public. Private authenticated point-to-point channels allow different strings to different recipients. There is no broadcast, setup, shared tape or pre-established correlation. Initial private coins are independent. Honest parties send in parallel, receive, send in parallel, receive, then output. They handle missing and malformed messages locally as specified. Padding is allowed.

We use stand-alone malicious security. The corrupt set is static and has size at most \(t\). Rushing means that the adversary can see the honest messages addressed to that set in a round before sending in that round. In the ideal experiment the adversary submits \emph{substitute inputs} for the corrupt parties, before seeing any honest information. All honest parties get the same value of \(f\) on these substitutes and the actual honest inputs. The ideal adversary sees that value, and may compute any private output. There is one simulator per adversary, not one per vector of honest inputs. The joint distributions of adversary output and honest outputs have total variation (TV) distance zero (perfect), or at most negligible \(\epsilon\) (statistical), for every input. In particular this covers adversaries outputting their views. A statistical protocol must still terminate with values in the output alphabet, not an abort option. The lower bounds use only fixed sets and even apply to unbounded simulators. All tables in the classification are fixed as the error tends to zero.

The guarantee is pointwise, not an average over inputs or a limit over changing functions. Any fixed public input lengths are allowed. Parties use finite strings and private coins (equivalently, finite distributions on local strategies for fixed finite message spaces). Security includes unbounded, nonuniform strategies. A common bound \(\epsilon\) covers all simulation errors, even without faults. The statistical constructions have \emph{exact all-honest correctness}. With faults they always output values; we bound the probability of any incorrect honest result for the simulated substitutes. Security also requires privacy and input independence. When \(t=1\), a later choice of whom to corrupt without prior observations of private traffic gives no extra information: one can sample the choice and time in advance and run that party honestly until then. We make no claim about a public transcript, concurrent composition or setup.

\paragraph{Literal-input alternative.}
If instead correctness must use even the \emph{original private inputs} of deviating parties, then for any \(t\ge1\) the exact answer is constants, for any number of rounds. A party can send nothing independently of its input; for two inputs differing only there the other parties have identical laws. For error below \(1/2\) this forces equality on each coordinate line. Even permitting abort cannot establish a strict separation with that reading: the deviator can instead perfectly imitate honest behavior at a different input, where delivery is required. This is not the usual ideal functionality for active MPC. In both readings \(t=0\) is trivial: exchange the inputs and pad.

\pdfbookmark[1]{Related work}{related}
\section*{Related work}
\paragraph{\texorpdfstring{T\kern0.04em wo}{Two}-round protocols.}
The classical feasibility results~\cite{BGW88,CCD88} do not impose a two-send limit; the honest-majority result of Rabin and Ben-Or~\cite{RB89} uses broadcast.
Even with broadcast, Gennaro et al.~\cite{GIKR02} rule out general two-round GOD for \(t\ge2\).
The perfect honest-majority protocol of Applebaum et al.~\cite{ABT18} and the information-theoretic branching-program protocol over secure channels of Garg et al.~\cite{GIS18} address semi-honest faults.

For malicious faults over point-to-point channels, Ishai, Kushilevitz and Paskin~\cite[Theorems~3 and~4]{IKP10} give two distinct statistical guarantees for \(\mathrm{NC}^1\): GOD for \(t=1,n\ge5\), and selective abort for \(n>3t\).
Every fixed finite table has a constant-size Boolean implementation after encoding; no uniform efficiency claim for growing tables is needed here.
At \((4,1)\), \cite[Theorem~4 and Appendix~E, full version]{IKKP15} gives statistical GOD for linear evaluation, in particular a common XOR with public binary coefficients.
Ananth et al.~\cite[Theorem~1.3, full version]{ACGJ19} achieve statistical selective abort for \(\mathrm{NC}^1\) at \(n>2t\), allowing different honest parties to be denied output.

\paragraph{Agreement and broadcast.}
Cohen, Garay and Zikas~\cite{CGZ20} distinguish the number and placement of broadcast rounds from total rounds for computational MPC with abort.
The changing-recipient hybrid in Section~\ref{sec:1.1} has precedents in the weak detectable broadcast proof of \cite[Theorem~1, full version]{DMRSY21} and the Byzantine agreement argument of \cite[\S2.2]{CHMOS19}. We use the comparison for two values on a single coordinate line and account explicitly for the agreement error at each step.

The four-round statistical protocol of \cite[ePrint, \S5]{CDRSY25} uses broadcast only in rounds two and three. For four rounds, their Theorem~3 requires second-round broadcast for oblivious transfer with straight-line simulation at \(n\le3t\); Theorem~7 requires third-round broadcast for some function at \(2t<n\le5t/2\).

\paragraph{Comparison with unrestricted rounds.}
For \(2t<n\le3t\), Cohen, Haitner, Omri and Rotem~\cite[Theorem~1.4, Proposition~5.2 and Theorem~5.5]{CHOR} characterize efficient common-output functionalities over secure point-to-point channels without a two-round limit. Their information-theoretic criterion is \((n-2t)\)-domination: there is a common fixed output that \emph{every} subset of that size can force by setting its inputs. By contrast, the preliminary forcing lemma~\cite[Lemma~3.2]{CHOR} allows the preselected value to depend on the controlled set. Under its hypotheses a \(q\)-round protocol with consistency error \(\delta\) has failure probability at most \((3q/2 + 1)\delta\) for forcing all honest outputs to that value. Thus the bound is negligible for polynomially many rounds and negligible \(\delta\); it does not give a uniform negligible bound for arbitrarily growing \(q\). Here \(q\) denotes rounds, not the alphabet parameter of Section~\ref{sec:9.1}.

Boolean AND satisfies domination (force zero), yet Section~\ref{sec:1} rules it out in two rounds for every such pair. For \(n>3t\) and \(t\ge2\), even transmitting a single bit of a designated sender separates the two-send constant case from unrestricted rounds: ordinary synchronous oral-messages Byzantine broadcast suffices~\cite[Theorem~1]{LSP82}, since the output itself discloses the bit and other inputs are unused.

\section{A two-send agreement obstruction}\label{sec:1}

Agreement and all-honest correctness rule out nonconstant tables in two cases. Even with statistical error, we never fix a rare honest tape and appeal to small \emph{average} error.
The party set is \(P=[n]\).
A \emph{row} of party \(i\) at input \(a\) is the vector of round-one messages it sends on a sampled tape.
Once all tapes and first-round incoming messages are specified, all honest round-two messages are determined.
Tapes may include output coins.
After the second send, a change on one link cannot reach a third party.

\begin{lemma}[Late change]\label{lem:late}
Give everybody their honest inputs and tapes.
If just one faulty party \(l\) plays honestly in round one and sends honest round-two messages except possibly to \(k\ne l\), then \(k\) outputs the all-honest value except with probability at most \(2\epsilon\), provided there is a third party.
\end{lemma}
\begin{proof}
An untouched honest party has its all-honest view. Beyond its correctness error, disagreement costs at most \(\epsilon\).
This covers a missing last message to \(k\) without assuming the simulator always extracts the real input of \(l\).
\end{proof}

\subsection{At least two possible corruptions}\label{sec:1.1}

For \(t\ge2\), \(n>2t\), two faults suffice to compare any two points on a coordinate line. At coordinate \(i\) the inputs are \(a,b\); all others are fixed.
The experiments share the honest tapes of \(P\setminus\{i\}\) and two independently sampled honest rows of \(i\) for \(a,b\).
The faulty party \(i\) sends a hybrid row and nothing in round two.
Successive hybrids change one addressee \(j\) at a time from the first row to the second.
Honest first sends coincide across this change, as do all second sends outside \(i,j\).

For a single change the comparison experiment corrupts \(i,j\) together.
Party \(j\) plays honestly in round one. The coalition can calculate both of \(j\)'s would-be round-two rows since it knows both messages from \(i\) and all first messages to \(j\).
It sends one version to an honest witness \(u\) and the other to a different honest witness \(v\).
Party \(i\) is silent in round two.
The witnesses have exactly the views in the respective consecutive experiments.
Thus their two outputs agree except with probability \(\epsilon\).
Agreement in the two one-fault experiments thus connects the outputs of any fixed observer other than \(i\) across the step with error at most \(3\epsilon\).

At either endpoint the faulty sender sends the honest second message to one honest witness and nothing to another.
These witnesses see the all-honest and silent experiments, respectively.
All-honest correctness and the two agreement comparisons cost at most \(3\epsilon\) at each end.
Thus different endpoint values imply \(1\le (3(n-1)+6)\epsilon\).
For zero or vanishing error the function is constant on every line, hence constant.
No privacy, rushing or input extraction was used.

\subsection{Three parties, one possible corruption}\label{sec:1.2}

Among three parties \(i,k,l\), a single fault suffices to compare inputs \(a,b\) of \(i\).
A faulty \(i\) runs independent copies for \(a,b\).
It sends to \(k\) as the first copy and to \(l\) as the second, \emph{in both rounds}, giving both copies the actual incoming first messages.
The view of \(k\) has exactly the law in this different experiment: \(i\) is honest at \(a\), and \(l\) is faulty, honest except for its last message to \(k\).
To generate that one message, \(l\) replaces its incoming first message from \(i\) by a fresh independent draw from the \(b\)-row marginal to \(l\).
It does not need any private message on another link.
This coupling works because there is no third recipient of the split row.
By the late-change fact \(k\) outputs the value at \(a\) with error at most \(2\epsilon\).
Interchanging the two copies and witnesses gives the value at \(b\) to \(l\) with the same bound.
Agreement in the split experiment costs \(\epsilon\).
Different values thus require \(1\le5\epsilon\).
Again only constants survive.

Both obstructions are tight where they apply: a constant is output locally with two dummy sends.
They hold also if a \emph{unanimous} abort is allowed: treat the common abort as just another label for agreement, and keep the all-honest correctness requirement.

\section{Perfect security with four parties and one fault}\label{sec:2}

At four parties the split still works if two rows agree at the third recipient. Perfect security thus forces the first message to distinguish different residuals.
The residual is \(r_{i,a}(z)=f(a,z)\), with inputs in their proper positions, \(z\in X_{-i}\).
The quotient of \(X_i\) by equality of residuals is the set \(T_i\) of types.
Party \(i\) is essential if \(|T_i|>1\).

\begin{lemma}[First message, perfect security]\label{lem:first}
For every \(i\ne j\), the supports of the first message from \(i\) to \(j\) for two different types of \(i\) are disjoint.
\end{lemma}

\begin{proof}
Overlapping supports would give two possible honest rows at \(a,b\) with the same entry to \(j\). Since the types differ, some fixed choice of the other inputs separates their outputs.
The remaining parties are \(k,l\).
The faulty sender \(i\) splits its row as in \S~\ref{sec:1.2}, sending the common entry to \(j\), the first version to \(k\), the second to \(l\), and simulating the two versions in round two for \(k,l\).
For \(k\) the comparison is with a late change: \(i\) is honest at \(a\), and the faulty party \(l\) replaces only the first incoming entry from \(i\) when computing its last message to \(k\), using the \emph{hardwired} entry of the second row to \(l\).
Party \(j\)'s message to \(k\) is correct in this comparison because of the common entry.
Thus \(k\) must output the first value.
Reversing the roles forces the second value at \(l\), a contradiction.
Here it is legitimate to restrict to positive-probability rows.
Equivalently one can condition the honest tape of \(i\) on its row in each of the two zero-error comparisons.
No such conditioning on a rare event is justified for statistical error.
\end{proof}

\paragraph{Privacy and rushing.}
For any party \(j\), each of its residuals on \(\prod_{i\ne j}T_i\) must be injective.
A corrupt \(j\) following the honest protocol at a fixed input and outputting its view learns the entire other-type vector in round one.
In the ideal world the honest output is deterministically the same residual on every input.
Thus with probability one the simulator uses only substitutes with exactly that residual (intersect finitely many probability-one events).
Its view law is constant on the fibers of the residual.
This proves injectivity.

Moreover, for any choice of a type \(s(z)\in T_j\) separately for every other-type vector \(z\), the patched table \(z\mapsto r_{j,s(z)}(z)\) is itself a residual of \(j\).
In fact a rushing \(j\) learns \(z\) before its first send, then plays honestly with fresh coins at that choice.
Perfect all-honest correctness applies (for fixed honest inputs the choice is fixed).
The same deterministic-output argument forces one ideal substitute implementing the entire table.

It follows that if two full type vectors have equal output, then they agree outside \(j\): otherwise a patched table using their respective \(j\)-entries at the two distinct arguments violates injectivity.
This holds for every \(j\), so the output is injective on \emph{full} type vectors.
If two parties were essential, either could serve as \(j\). The other-type domain would have at least two elements, allowing a nonconstant patch.
Full injectivity prevents its being any fixed residual.
Hence at most one party is essential.

\paragraph{Matching protocol.}
If a single party is essential, in round one it sends its output value to everyone else.
In round two the other three send each other their received value.
Each of the three takes a majority of the three reports counting its own, with a fixed tie/default rule in the image of \(f\); parse invalid values as a fixed image value.
An honest essential party outputs its own value.
When the sender is honest two of the three reports are correct and the corrupt view is simulatable from the output.
When the sender is faulty all three other parties use exactly the same reports; the simulator can obtain them without any honest input, submit a preimage, and simulate the remaining messages.
This gives perfect GOD.
Thus the perfect four-party class is \emph{essentially unary}, including constants.

\section{Residual tests for the other single-fault cases}\label{sec:3}

For the remaining cases the issue is which residuals a faulty sender can learn together. One substitute must account for all the answers, even when a first message reveals less than a type.
For inputs \(a,b\in X_i\), the notation \(a\succeq_i b\) means that \(r_{i,b}\) is a function of \(r_{i,a}\).
Equivalently every pair of columns merged by row \(a\) is merged by row \(b\).
Here \(a\equiv_i b\) denotes mutual refinement (equality of partitions, not necessarily of values), and \(a\bowtie_i b\) means that some \(c\in X_i\) refines both.
All these relations are tests on the table alone.

A \emph{label system} consists of a partition \(L_{ij}\) of \(X_i\) for each ordered pair \(i\ne j\); also write \(L_{ij}(a)\) for the block name.
The labels visible to the receiver form the tuple
\[
 D_j(x_{-j})=(L_{ij}(x_i):i\ne j).
\]
The system is \emph{admissible} when:

\begin{description}
\item[Disclosure:] \(f(x)=f(x')\) implies \(D_j(x_{-j})=D_j(x'_{-j})\) for every \(j\).
\item[Pasting:] for each \(j\) and any choice of \(a_d\in X_j\) per possible label tuple \(d\), some \(b\in X_j\) satisfies
  \[
    r_{j,b}(z)=r_{j,a_{D_j(z)}}(z)\quad\text{for every }z\in X_{-j}.
  \]
\end{description}

A pair \(a,b\in X_i\) is \emph{linked} if \(L_{ij}(a)=L_{ij}(b)\) for \emph{some} \(j\ne i\).
Each test asks for an admissible system such that:

\begin{description}
\item[B:] every linked pair satisfies \(a\bowtie_i b\).
\item[E:] every pair satisfies \(a\bowtie_i b\), and every linked pair satisfies \(a\equiv_i b\).
\end{description}

Neither test quantifies over protocol sizes, tapes, probabilities or simulators.
The all-one-block system is always admissible.
For example, even with no labels, B holds if each party has a row refining all its rows.
In E the unconditional pair requirement is equivalent to existence of such a row, by iteration on the finite row set.
First-message laws yield admissible labels even when the messages themselves are randomized.

\subsection{\texorpdfstring{F\kern0.04em rom}{From} first messages to admissible labels}\label{sec:3.1}

When one corruption is allowed (\(t\ge1\)), a rushing receiver \(j\) can base its first send on its incoming messages.

\begin{lemma}[Disclosure and pasting]\label{lem:pasting}
Given any perfectly secure protocol, label \(X_i\) for receiver \(j\) by equality of first-message laws to \(j\).
For a statistically secure sequence, pass to a single subsequence along which all the finitely many pairwise total variation distances between such laws converge.
Label by \emph{zero limiting distance}.
This is an equivalence relation by the triangle inequality.
These label systems are admissible.
\end{lemma}

\begin{proof}
The simulator submits a substitute for \(j\) before seeing any honest information. One distribution on substitutes therefore governs every column in \(Z=X_{-j}\).
Each row of \(j\) gives a vector of point masses \((\delta_{r_{j,a}(z)})_{z\in Z}\).
Let \(K\) be their convex hull. Every ideal law of the honest output as a function of \(z\) lies in \(K\).
\emph{Equal-output comparison.} If \(r_{j,a}(z)=r_{j,a}(z')=y\), then the incoming first messages to \(j\) have zero (limiting) distance at \(z,z'\).
In this comparison \(j\) runs honestly at \(a\) and outputs its view.
On each column the ideal honest output differs from \(y\) with probability at most \(2\epsilon\).
The two simulations share their coins.
Outside a set of probability at most \(4\epsilon\), the simulator sees the same output on both runs and produces the same view.
Transferring back to the real laws costs at most \(2\epsilon\) more.
In particular such columns have equal \(D_j\).

\emph{Pasting.} Two distinct labels on an incoming link \(i\to j\) give the receiver a test.
For each protocol an event on that message witnesses the distance between representatives of the two labels.
In the statistical case a further subsequence ensures convergence of its probabilities on every \(x_i\).
The probabilities (or limits) \(p_z\) at column \(z\) differ between the chosen labels and are equal within each label.
There are only finitely many such tests, one per link and pair of labels.
A rushing party can choose between honest behavior at any two inputs according as the event holds or not, sampling fresh local coins.
This implies
\begin{equation}\label{eq:mix}
       u,v\in K \quad\Longrightarrow\quad
       (p_z u_z + (1-p_z)v_z)_{z\in Z}\in K.
\end{equation}
For actual rows this follows because the probability of deviating from the selected all-honest value is at most the sum of the two all-honest error probabilities, even under selection.
Ideal simulation and closedness of \(K\) give the claim for these rows. For general \(u,v\), convexity allows us to average over independent choices of the two rows.
No new physical rounds are used.

Equation~\eqref{eq:mix} yields exact pasting on either side of any threshold not among the finitely many \(p_z\)'s.
In a binary tree of mixtures~\eqref{eq:mix}, a leaf carries \(u\) or \(v\) according as the fraction of successes on the branch exceeds the threshold or not.
At column \(z\) the resulting mixture weights are the corresponding binomial probabilities.
They converge to the threshold decision by the law of large numbers, and closedness keeps the limit in the hull.
Thresholds separating all distinct probabilities give precisely the joint partition \(D_j\).
Composing the pastes along a decision tree gives any prescribed choice of actual rows on these blocks.
The paste is deterministic in every column, so a convex combination giving it can use only that table.

\emph{Disclosure.} If \(f(x)=f(x')\) but the two columns for \(j\) have different labels, pasting allows the two corresponding \(j\)-inputs on those distinct blocks.
The pasted row merges the columns, contradicting the first paragraph of the proof.
This proves disclosure.
\end{proof}

\subsection{Decoding and necessity with zero error}\label{sec:3.2}

For \(t=1,n\ge5\), an honest receiver \(i\)'s tape, own input, entire incoming first round and \emph{any \(n-3\) second replies} in an all-honest run determine \(f\) perfectly.
Otherwise two runs would have the same partial view and different values.
A common completion uses the first omitted sender's reply from one run and the second's from the other.
This full view is possible in each run by just one faulty sender changing only its last message to \(i\).
By the late-change fact with perfect security, both values would have to be equal.
Thus any all-honest completion gives the same decoding.
The zero-error argument uses finite messages and possible honest tapes (one may collapse local coins to deterministic local strategies in finite alphabets).
The changed reply can be a fixed string: the sender need not recognize the run, because a contradiction on any positive-probability event suffices.

Consequently, if \(i\) sends a row agreeing with a possible honest row at \(a\) on \(n-3\) recipients, a faulty \(i\) can learn \(r_{i,a}(z)\) from the replies.
It keeps the corresponding hypothetical tape.
All first messages from the other parties are independent of that row, and the second messages from the matching recipients are exactly as in the hypothetical honest run.
The same faulty party can learn two such rows on the same honest inputs whenever the two recipient sets can be filled consistently.
This forces \(a\bowtie_i b\): the simulator outputs both answers correctly at every column.
Coupling all columns by using the same simulator tape, with probability one the single ideal substitute on that tape determines both answers at every column.
If the actual honest output is forced to be \(r_{i,a}\), the substitute must have that row, forcing \(a\succeq_i b\).

For \(n=6\), two triples in the five recipients can intersect in just one position \(j\).
If the two rows are linked there by the label system of \S~\ref{sec:3.1}, honest tapes with the same entry to \(j\) exist and supply the two triples.
This proves necessity of B.

For \(n=5\), two pairs can be disjoint, forcing unconditional \(\bowtie_i\).
A link at \(j\) also permits a triple agreeing with an honest row at \(a\) and a pair agreeing with one at \(b\), overlapping at \(j\).
Party \(i\) sends in round two as if at \(a\), with the chosen tape.
Any member of the triple sees what it would see in the all-honest run at \(a\), except possibly the second reply of the party outside the triple and different from \(i\).
Any such change to one reply preserves its output by zero-error late change.
Hence the honest result is forced to \(r_{i,a}\).
The pair gives knowledge of \(r_{i,b}\), so \(a\succeq_i b\).
Reversing the roles gives equivalence, as required by E.

\section{Perfect protocols for one fault at five or more parties}\label{sec:4}

For \(t=1\) and \(n\ge5\), the same overlaps that forced refinement now let us extract one input accounting for every query.
The protocol assumes E for five parties, B for six, and no restriction for seven or more (trivial labels).
It uses passive private simultaneous messages (PSM), but \emph{does not assume any soundness of PSM against a faulty client}.
Related ingredients, including CNF shares and sets of PSM senders, occur in Ishai, Kushilevitz and Paskin~\cite[\S4]{IKP10}, whose Theorem~3 gives statistical security for these fixed tables at \(n\ge5\).
For zero error, the decoder compares answers from two sizes of client sets.

In \S\S~\ref{sec:4}--\ref{sec:7} all fields follow a fixed public order by instance and link.
The receiver parses what it actually obtains: a fixed invalid symbol for an ill-formed dealer entry or packet, a fixed dummy tape for a bad setup string, and failure for an ill-formed second-round instance.
The simulator applies the identical rules.
A missing whole message has the corresponding defaults in every slot.
Client records in a table may truthfully contain invalid \emph{incoming} packets.
Invalid claimed honest-generation records, out-of-domain client data and illegal output codes are rejected, not interpreted as other valid outputs.
Distinct failure, conflict and value tags are reserved.
This makes all the local rules total; no one communicates a check result or requests a retry.

\subsection{Tools and first round}\label{sec:4.1}

The passive PSM model goes back to Feige, Kilian and Naor~\cite{FKN94} and its multi-client extension to Ishai and Kushilevitz~\cite{IK97}.
\emph{For any fixed finite table} \(F\) of their inputs, clients sharing a fresh secret random tape can reveal just \(F\) to a referee in one message each.
The clients pad domains to binary strings and randomly translate each index independently by XOR.
One client sends the whole permuted table with each cell masked by the XOR of independent uniform pads, one pad per client per cell.
Each client sends its translated index and its own pads on the slice indicated by that index.
Exactly the addressed cell can be opened.
Conditional on the value opened, the indices and disclosed pads can be simulated as independent uniform strings, the addressed ciphertext is determined, and all other ciphertexts are independent uniform because each has a fresh undisclosed pad.
The shared tape is unknown to the referee.
In round one a designated client distributes this tape to the other clients for this instance alone.
PSM tapes are never table inputs.

For dealer \(i\), let \(R_i=P\setminus\{i\}\) and \(m=n-1\).
The dealer encodes \(X_i\) injectively into a binary vector space and samples a uniform additive decomposition of the encoding into \(m\) parts indexed by \(R_i\).
Its entry to recipient \(j\) consists of \emph{all but part \(j\)} and the label \(L_{ij}(x_i)\).
These entries and the fresh PSM tapes constitute round one.
One entry has input-independent uniform parts. Invalid entries have a distinguished symbol.
Any two entries, if extendible to a valid deal, uniquely fix the entire deal, by taking the union of their parts and decoding the sum.
A set of at least two entries is \emph{consistent} when extendible, including all labels and the image check.
The dealer knows its own whole deal.
This is not verifiable secret sharing: the one-send deal has no separate sharing phase with a commitment guarantee as in~\cite{FGGRS06}.

\subsection{Extraction from a faulty row}\label{sec:4.2}

\begin{samepage}
For a row \(\rho\) sent by \(i\), call the values reconstructed on consistent subsets of \(R_i\) of size \(m-2\) its queries.
Two rules determine \(e_i(\rho)\), with public tie breaks:

\begin{enumerate}
\item A consistent subset of size \(m-1\), if present, supplies its value.
\item Otherwise the extract is an input refining all queries, with a fixed default if there are none.
\end{enumerate}
\end{samepage}

This is well-defined and \emph{even in case 1} the extract refines every query.
Two consistent \((m-1)\)-sets overlap in at least two places and so reconstruct identically.
For \(m\ge6\) any two query sets overlap in at least two places, so their values coincide.
For \(m=5\) two query triples of different values intersect in exactly one recipient, where they have the same label.
There cannot be three different values: two such triples cover all five positions and a third triple must meet one of them in at least two.
B supplies a common refinement of the two linked values. A consistent four-set already fixes the value of every consistent triple.
For \(m=4\), E supplies a common refinement of all rows.
If a consistent triple exists, each query pair meets it somewhere, so the query is equivalent to the triple's value by E.

\subsection{Second round and local decoder}\label{sec:4.3}

For each referee \(r\) and each \(S\subseteq P\setminus\{r\}\) of size \(n-2\) or \(n-3\), the clients in \(S\) send a PSM to \(r\).
Client data consist of its own input and deal and its incoming dealer entries.
The table examines the deals of \emph{all dealers except \(r\)} as seen in \(S\).
A dealer in \(S\) supplies its own full deal, which must be valid for its declared input and match its entries there.
A dealer outside \(S\) has at least two entries there.
The table has two possible responses:

\begin{itemize}
\item If any of these non-\(r\) tests fails, return the full client data of \(S\), tagged \texttt{conflict}.
\item Otherwise return the predicted entries to \(r\) of every non-\(r\) dealer, and, if the \(r\)-entries on \(S\) are consistent, the value of \(f\) on the reconstructed inputs.
If those entries are inconsistent replace just the value by a marker.
\end{itemize}

A referee decodes each instance separately, with a marker on parse failure.
These markers are internal, \emph{not abort outputs}.
The referee enumerates candidates: a fault \(i\ne r\), honest deals and inputs of all parties except \(i\) (respecting \(r\)'s own data), and any row \(\rho\) of \(i\).
A candidate must match the actual entries received by \(r\) and every decoded table answer for \(S\subseteq B_i=P\setminus\{r,i\}\) as computed in that candidate. Other answers do not count.
The referee outputs \(f\) on the honest inputs and \(e_i(\rho)\) of any passing candidate, or a fixed image value if none passes.

\paragraph{Correctness.}
The real candidate passes, since all clients in its required instances are honest.
If nobody is faulty designate any other party as the fault; its valid row extracts to its input.
Two passing candidates with the same fault \(i\) must match the answer for \(S=B_i\).
A \texttt{conflict} gives all data except those of \(i,r\); together with \(r\)'s data this fixes the honest inputs and all of \(\rho\).
Otherwise the \(m-1\) entries of \(i\) there are consistent and the answer includes exactly the required value, since \(r\) is honest.

For two different putative faults \(i,h\), both candidates must match the decoded answer for \(S=P\setminus\{r,i,h\}\).
In one candidate only \(i\) could cause a non-\(r\) conflict, in the other only \(h\).
A \texttt{conflict} would disclose the identical underlying data in both and hence the same nonempty set of conflicts, impossible.
So both give the same predictions for all entries to \(r\).
Each prediction must equal the actual entry, since the dealer is honest in at least one candidate.
Thus the consistent deals on \(S\) extend to \(S\cup\{r\}\) in both, in particular giving a consistent \((m-1)\)-set for each putative faulty dealer.
The included function value is the required output in both.
This proves that no answer supplied using dishonest clients can affect the result.
All honest referees output the value for the same real extract.

\subsection{Simulation of a rushing row}\label{sec:4.4}

A corrupt \(i\) can choose its row after seeing its incoming first messages.
Sampling them requires only \(d=D_i(z)\): the parts and setup tapes are independent and uniform as specified.
As referee it receives PSM messages only from all-honest sets with fresh secret tapes.
There are no non-\(i\) conflicts there.
Predicted entries are exactly the ones already given to it.
For its own row, consistency and reconstructed values are known to the simulator.
Every returned function value is a function of \(r_{i,e_i(\rho)}(z)\) by \S~\ref{sec:4.2} (consistent larger subsets contain query sets).
The simulator samples each instance independently by passive PSM simulation, then lets the adversary finish.
Tapes for instances where \(i\) acts as a client are separate, and it sees no incoming second messages in that capacity.

The simulator must submit a substitute \emph{before} it knows \(d\). It runs one first-round branch per possible \(d\) with the adversary, using fresh randomness of the prescribed law (the initial adversary tape may be the same).
Pasting the branch extracts gives a \emph{single} ideal input with the appropriate row on each block.
After submission, the ideal output \(y\) identifies the actual label tuple by disclosure. That tuple selects the branch the simulator finishes using \(y\).
For each fixed honest input the selected branch has the correct marginal. Thus the honest output and entire adversarial view have exactly the joint real law, even under rushing.

\section{Statistical necessity at four parties and checked messages}\label{sec:5}

At four parties, statistical error precludes relying on rare transcripts. A coupling still forces B. For the converse we need a way to check a faulty client's contribution.

\subsection{Necessity of B for four parties}\label{sec:5.1}

Under the admissible labels of \S~\ref{sec:3.1}, a link means vanishing first-message distance.
If \(a,b\in X_i\) are linked at \(j\), the honest tapes of \(i\) at these inputs admit a coupling in which the first messages to \(j\) coincide except with probability \(o(1)\) along the subsequence.
The coupling is maximal on those two messages, with the tapes sampled conditionally thereafter.
These are unbounded information-theoretic experiments.
Party \(i\), now faulty, sends the common entry to \(j\), the \(a\)-entry to \(k\), and the \(b\)-entry to \(l\); failure of the coupling can be handled arbitrarily.
From its own incoming data it computes two would-be outputs:

\begin{itemize}
\item the one at \(a\), using that tape, all incoming first messages, the second messages of \(j,k\), and a missing second message from \(l\);
\item the one at \(b\), with \(j,l\) instead, omitting \(k\).
\end{itemize}

Individually these embed the late-change experiments of \S~\ref{sec:1}, except on the coupling failure event: the marginal tapes are honest, and the parties' incoming messages to \(i\) in round one do not depend on which first row it sends.
Thus the pair is \((r_{i,a}(z),r_{i,b}(z))\) except with probability \(o(1)+4\epsilon\).
This argument generalizes the two-query idea of Ishai, Kumaresan, Kushilevitz and Paskin-Cherniavsky~\cite[\S5.1, full version]{IKKP15}; the late-change comparison here is needed because all coordinates can matter and the output is common.

The simulator must give the correct pair with error \(o(1)+5\epsilon\) at every column.
Its coins can be coupled across \emph{all} finitely many columns.
For large enough parameters the union bound gives a tape correct on all columns.
Its substitute is fixed, and the simulated pair on this tape depends only on the ideal value.
The substitute therefore refines both rows, proving B.
Unlike \S~\ref{sec:3.2}, this comparison omits just \emph{one} second reply and never fixes a rare transcript.

\subsection{Checked simultaneous messages}\label{sec:5.2}

The passive messages of \S~\ref{sec:4.1} protect privacy but leave a faulty client free to alter a block.
For a finite, deterministic table \(F\) of client data we need just two guarantees.
The faulty-client guarantee requires at least two clients, so that another client can verify the selected block.
A separate referee receives one message per client.
A security parameter \(s\) controls errors.

\begin{enumerate}
\item With all clients honest the output is exact and suffices to sample all messages the referee sees.
The instance tapes are fresh and hidden from the referee.
\item With one bad client, an honest referee may internally discard the instance.
Except with negligible error, any retained result equals \(F\) on the actual honest data and an input for the bad client \emph{readable from its own sent message and the common tape of a designated honest-generator copy}.
In particular there is no choice of this input using the honest clients' private second-round messages to the referee.
\end{enumerate}

The check relies on a passive PSM in which, given the common tape, each payload block depends only on one client input symbol.
The translated index of the symbol (the symbol XOR an independent secret translation) is also sent.
In \S~\ref{sec:4.1} the entire client input is one symbol. Given the tape, the masked table is independent of the inputs and can accompany every choice of the designated client's symbol.
A bit-symbol version follows.
The symbol domains are padded and the table is defined on invalid data.

In one copy the common tape has an independent \(s\)-bit salt for each target client, each of its symbols, each translated choice of that symbol and each \emph{other} client as verifier.
The target sends its selected blocks, translated choices and corresponding selected salts.
Each verifier knows both possible blocks for a binary symbol, or the whole list for a larger alphabet, since it has the tape.
For each list entry it samples a fresh uniform binary matrix \(H\) of output length \(s\) privately after round one, and sends to the \emph{referee}
\[
                  H,\qquad H\cdot\text{block}\ \oplus\ \text{salt}.
\]
The block is a fixed-length binary string. The referee checks formats and all selected entries against the payload and salts.
It ignores unselected checks for decoding.
In an all-honest instance, unselected tags have independent undisclosed pads and selected tags are simulatable from the sent payloads and fresh selected salts.
Thus the extra data cost nothing in privacy.

For an honest-generator copy all honest clients share a correct common tape.
If the target is faulty, its advertised translated choices already specify its input in that copy, before it can see any private checks sent by an honest verifier to the honest referee.
An altered block passes that verifier's check with probability at most \(2^{-s}\), since the product of a nonzero difference with a fresh uniform matrix is uniform; a wrong salt alone cannot help.
Even a rushing target does not see those matrices.
Thus, except for the union bound over checked blocks, either the referee discards or the passive decoder evaluates exactly the stated table on the specified inputs.
This conclusion does not require that the faulty client choose its symbols honestly, and holds even if it knows every bit of the shared tape.
Each client generates the tape for one independent copy and distributes it to the clients in round one.
The referee discards unless the checks succeed and the decoded table results agree in \emph{all} copies.
At least one generator is honest whenever there are at least two clients and at most one is faulty.
All copies run in parallel.
The proofs extract the advertised input from one fixed honest-generator copy before testing acceptance.

\paragraph{Size detail.}
The table version suffices with unrestricted communication.
For polynomial overhead in \(s\) for fixed \(f,n\), the large payloads in \S~\ref{sec:7} can use the following bit-symbol implementation.
This avoids an exponential union bound in the security parameter without assuming efficiency.
Each output bit of a fan-in-two Boolean formula of depth \(O(\log s)\) admits a product of permutations in \(S_5\), each a constant or selected by one client input bit. The product is a fixed 5-cycle on true and the identity on false.
Barrington's branching-program construction~\cite{B89} gives this representation.
Leaves are immediate, negation inverts the product and multiplies by the target cycle, and AND takes the group commutator of two products with target cycles chosen so their commutator is the desired cycle.
For example \((12345),(13542)\) have a 5-cycle commutator (composition right to left, \(ABA^{-1}B^{-1}\)); conjugate both for any target.
OR follows by negation.
The length is at most exponential in depth and thus polynomial in \(s\).
To randomize a product \(g_1\cdots g_L\), the clients send factors \(U_{h-1}^{-1}g_h U_h\) with \(U_0=U_L=1\) and all inner permutations independently uniform on the common tape.
These factors are uniform conditioned on their product (the inner masks are uniquely determined given a factorization).
The clients group factors by the selecting bit, attaching constant factors to any block.
Independent masks per output bit and independent translations per input bit prevent the grouping and translated choices from revealing the input.
This proves passive privacy and gives exactly two candidate payload blocks per input bit for the checks.
All table operations below on growing strings are equality, copying, multiplexing, parallel binary matrix operations and constant-size lookups (sizes depending on \(n,f\)); each bit has a logarithmic-depth formula.
The privacy calculation uses exact uniform permutations. For bounded fair-bit sampling in the statistical bit implementation, enumerate the 120 permutations and accept the first seven-bit draw below 120 (indices start at zero). After \(b\) rejected draws use the identity permutation. The product still telescopes, so all-honest correctness is exact. Coupling the real execution to exact draws costs at most \(D(8/128)^b=D\,16^{-b}\) in TV for at most \(D\) honest permutation samples across all instances, in addition to the block-check error. The ideal simulator can remain exact. For fixed \(f,n\), \(D\) is polynomial in \(s\), so \(b=s\) suffices. This charge does not apply to the one-symbol bounds.
No computational hardness assumption is used.

\section{Statistical security with one fault at five or more parties}\label{sec:6}

With at least five parties the referee can omit one dealer at a time. This gives a self-contained protocol for all tables in the statistical range of Ishai, Kushilevitz and Paskin~\cite[Theorem~3]{IKP10} cited in \S~\ref{sec:4}.
The first round combines the CNF deal of \S~\ref{sec:4} with \emph{no labels} and the setup of \S~\ref{sec:5.2} for the instances below.
A dealer's extracted input is the value of a consistent \((m-1)\)-subset of its \(m=n-1\) entries, or a fixed default if there is none.
The value is unique: \(m\ge4\) forces at least two positions of overlap.

For every referee \(r\) and omitted dealer \(d\ne r\), the checked PSM clients \(S=P\setminus\{r,d\}\) supply their inputs, full deals and incoming entries.
Each client's recorded parts must sum to the encoding of its declared input.
The table:

\begin{itemize}
\item checks that every client's own deal is valid for its declared input and matches the entries received from that client by every other client; a failure invalidates the result;
\item returns predictions of the clients' entries to \(r\) from these deals and the actual entries received by the clients from \(r\);
\item if the entries from \(d\) on \(S\) are inconsistent, returns the client data tagged \texttt{raw}; otherwise it uses the reconstructed \(d\)-value, client inputs and reconstructed \(r\)-value to return \(f\) (or a marker if the \(r\)-entries are inconsistent).
\end{itemize}

An honest referee ignores invalid or discarded results and requires all predicted entries to match what it received, and the reported entries from it to match what it sent.
A \texttt{raw} answer allows it to complete the \(d\)-row with its actual entry, apply extraction, and compute the function on that extract, client inputs and its own input.
A regular answer already contains the value.
The referee outputs any passing answer, or a fixed image value if the list is empty.

Suppose the fault is \(c\ne r\).
Omitting \(c\) gives an all-honest client set and the target value: either a consistent \((m-1)\)-set, or full data for extraction.
For a retained answer omitting \(d\ne c\), soundness in \S~\ref{sec:5.2} binds the faulty client to its alleged data except for the stated error.
The alleged deal of client \(c\) matches all other clients' actual entries and the referee's, giving \(m-1\) true positions of its row.
Its input therefore equals the actual extract.
As to \(d\), the other honest clients and \(r\) hold \(m-1\) consistent entries from the honest dealer \(d\).
A \texttt{raw} answer will extract that input.
If the table instead reconstructs from its client set, that set has \(n-3\ge2\) honest clients, also fixing the real \(d\)-input.
Every retained answer thus agrees except for negligible error.
All-honest correctness is immediate.

For a corrupt referee all clients are honest, no \texttt{raw} case occurs, and the predicted entries and those originally sent by the referee are known.
Every returned value corresponds to a consistent \((m-1)\)-set of the corrupt dealer and hence its unique extract.
The simulator samples its input-independent first view, obtains the row, submits the extract and simulates all checked messages as in \S~\ref{sec:4.4}.
The only error in joint simulation is the negligible probability of an incorrect honest result.
In the one-symbol table implementation it is at most \((n-1)(n-2)2^{-s}\): choose one honest-generator copy and one honest verifier in each instance with honest referee and faulty client.
Only one selected block in that copy need be checked in the bound, not one per possible input.
All copies must agree for an answer to be used.

\section{Four-party statistical security: sufficiency of B}\label{sec:7}

At four parties, omitting a dealer and a referee leaves just two clients.
Two recipient pairs can reconstruct different values for the same dealer, and the referee may itself hold evidence of the second value.
Returning the evaluation on a consistent client pair need \emph{not} suffice: a common refinement can reveal strictly more than either query.
Our protocol discloses the extra data conditionally, leaving enough randomness hidden to authenticate client claims \emph{after rushing}.

\subsection{First round and extraction}\label{sec:7.1}

The labels witnessing B ensure a common refinement for queries whose valid pairs share a recipient.
A dealer \(d\) sends each of its three recipients \(u\) a \emph{base} \(B_u\) as in \S~\ref{sec:4.1}: two of the three additive parts and the label to \(u\).
Bases on each link form a fixed finite alphabet. Two jointly extendible bases determine the whole base deal.
Encodings have fixed lengths. The following data are separate for each dealer; we suppress \(d\) in subscripts.

For each ordered pair of distinct recipients \(v,u\), \(d\) samples independent uniform strings
\[
                  K_{v,u}[U]=(P,V,W),\qquad
          |P|=L,\quad |V|=|W|=s,
\]
one for each possible base \(U\) to \(u\).
Here \(L\) is specified below.
The dealer sends the whole table to the \emph{verifier} \(v\) but only \(T_{v,u}=K_{v,u}[B_u]\) to the \emph{holder} \(u\).
Thus the full packet to \(u\) contains its base, its two tables as verifier, and its two tags as holder.
The dealer retains the whole deal. Randomness is independent across dealers, directions and cells.
The only other setup is the independent checked PSM tapes of \S~\ref{sec:5.2} exchanged by each client pair for each referee.

Packets at \(v,u\) form a \emph{valid pair} if they are well formed, their bases are jointly extendible and both tests
\[
               T_{v,u}=K_{v,u}[B_u],\qquad
               T_{u,v}=K_{u,v}[B_v]
\]
pass.
Malformed packets, including omissions, are invalid for all their pairs.
Only a base deal needs to be reconstructed from a valid pair.
For a possibly malicious dealer, take the set \(Q\) of \emph{distinct input values} on all its valid pairs.
There are at most two: if all three pairs are valid, all copies of each additive part agree and the sum is the same throughout.
If there are two different values their pairs share a recipient, hence the two values are linked at its label.

The extract \(e_d\) of the actual packets is a default if \(Q\) is empty, its unique member if it is a singleton, and a fixed common refinement of its two members otherwise.
Such a refinement exists by B.
In every case the extract refines every query.
A packet at a single recipient of an honest dealer, apart from its label, has a law independent of the input: its two additive parts and all its tables and tags are independent uniforms.
All rules below are local and deterministic given the indicated coins.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} elementary properties of the cells}\label{sec:7.2}

For a fresh uniform binary \(s\times(L+s)\) matrix \(H\), write
\[
         h_H(P,V,W)=V\oplus H(P\Vert W).
\]
Two different fixed strings have equal images with probability at most \(2^{-s}\).
Indeed if only \(V\) differs they never collide; otherwise each random row gives a fair difference bit.
Also for a fresh uniform cell \(K=(P,V,W)\), an \(L\)-bit payload \(M\) independent of it and a fresh \(H\), the pair
\begin{equation}\label{eq:masked}
                         P\oplus M,\qquad h_H(K)
\end{equation}
is uniform independent of \(M\) given \(H\), and \emph{\(W\) is still uniform}, even given \(M,H\) and~\eqref{eq:masked}.
Indeed \(P,V\) are uniquely determined for each fixed \(W\). We will need this residual randomness in all off-base cells at once.

\subsection{Second-round tables}\label{sec:7.3}

For each referee \(r\) and omitted dealer \(d\ne r\), the remaining two parties \(j,k\) are the clients of the checked PSM of \S~\ref{sec:5.2}.
Each client supplies its own input and complete outgoing deal, its incoming packets, and fresh random matrices for the boxes below.
The latter are sampled independently in round two and used as table inputs, \emph{the same} in the different generator copies of this table.
Honest clients' matrices are not known in round one.
Packet data for different dealers do not include PSM tapes or these matrices.

The table rejects unless each client's dealer-generation record is valid at its asserted input and matches its packet at the other client.
It predicts the clients' \emph{full outgoing packets to \(r\)} and echoes their two packets \emph{from \(r\)}.
For the omitted dealer \(d\):

\begin{itemize}
\item If its packets at \(j,k\) are \emph{not} a valid pair, the table returns both full packets and client inputs, tagged \texttt{raw}.
\item Otherwise let \(a\) be their reconstructed value, \(B^*\) the predicted \emph{base} to \(r\).
The table returns \(B^*\) and the evaluation \(y_a\) of \(f\) on \(a\), the client inputs and the value from the two packets from \(r\) (a marker for \(y_a\) if the pair is invalid). It includes boxes but does \emph{not} reveal \(a\) or the client inputs openly.
\end{itemize}

For each \(v\in\{j,k\}\) and base \(U\ne B^*\) for \(r\), fresh independent matrices \(H,G\) from \(v\) for this slot give the box
\begin{equation}\label{eq:box}
 \begin{split}
  K &= K_{v,r}[U]=(P,V,W) \text{ held by }v,\\
  M &= \operatorname{enc}(x_j,x_k,a,B_v, h_G(T_{r,v})),\\
  \mathrm{box}_{v,U} &= (H,G,\ P\oplus M,\ h_H(K)).
 \end{split}
\end{equation}
All bases, tags and keys here are for \(d\).
The length \(L\) is the fixed padded length of this encoding: the two client inputs, one dealer input, one base, and \emph{one \(s\)-bit string}.
No full packet, tag or table is encoded in \(M\).
Thus this length specification is not recursive.
The reverse tag \(T_{r,v}\) is in \(v\)'s packet and uses the opposite direction to the cell in~\eqref{eq:box}.
Syntactic checks and designated markers make the table total; rejected answers never pass the next step.

\subsection{Reconstruction at an honest referee}\label{sec:7.4}

An honest referee discards internally any failed checked PSM, any rejected table, any answer whose predictions or echoes differ from \(r\)'s actual incoming or outgoing client packets, and any normal answer missing \(y_a\).
In particular a false claim about a client's own outgoing deal must match the packets at the other client and the referee if both are honest.
The two kinds of surviving answers provide different evidence of a second query.

\begin{itemize}
\item \texttt{raw}: the two claimed \(d\)-packets and \(r\)'s own received \(d\)-packet determine \(Q\) and the extract by \S~\ref{sec:7.1}. The referee evaluates the function on this extract, the supplied client inputs and \(r\)'s input.
This answer has \emph{priority} exactly if \(|Q|=2\).
\item Normal: the initial proposal is \(y_a\), without priority.
If the actual \(d\)-packet at \(r\) is well formed with base \(U\ne B^*\), the referee tries both boxes in column \(U\).
For verifier \(v\), the referee checks that \(h_H(T_{v,r})\) equals the last field before unmasking with the prefix of \(T_{v,r}\).
The payload must be well formed, the disclosed \(B_v\) jointly extendible with \(U\), and the reverse digest equal to \(h_G(K_{r,v}[B_v])\) using \(r\)'s table.
If these tests pass, the referee reconstructs the base-pair value \(b\).
If \(b\ne a\) with \(a\) from the payload, it applies the common-refinement rule to \(\{a,b\}\), evaluates on that refinement, the disclosed client inputs and \(r\)'s own input, and gives this answer \emph{priority}.
The referee ignores malformed or undefined proposals and breaks ties by public deterministic rules.
\end{itemize}

The referee outputs a priority answer if present, otherwise any passing answer, or an arbitrary fixed image value if none passes. There is no abort.
Outside a negligible event, \emph{all} priority answers are correct, and in their absence all passing answers are correct. The proof depends on what remains hidden from a rushing client.

\subsection{What a corrupt referee can see}\label{sec:7.5}

By rushing, the one corrupt party \(c\) sees all its second messages as referee before its last send as a client. We need their joint law.
In every such instance both clients and the omitted dealer are honest.
No \texttt{raw} answer occurs.
Client predictions equal previously received packets, echoes are known, and the omitted dealer's predicted base is its actual one to \(c\).
Every returned evaluation uses a valid pair of \(c\)'s packets, hence is a function of the ideal output at its extract.
The marker for a non-query is determined by those same packets.

Initially \emph{all} off-base cells \(K_{v,c}[U]\), \(U\ne B_c\), of all honest dealers are independent uniforms hidden from \(c\).
With \(c\) as referee each such cell is used for exactly one box.
No payload in this family contains or depends on any such cell: the reverse tags in~\eqref{eq:box} come from tables sent to \(c\) \emph{as verifier}.
No prediction or echo reveals these off-base cells.
The other appearances of a cell inside a client deal or a client-to-client comparison in these tables affect no public result: those honest checks always succeed.
Thus~\eqref{eq:masked} applies jointly, conditional even on the honest inputs and the other deal randomness.
The simulator samples fresh box matrices and two independent uniform strings for the last two fields.
Conditional on this view, the \(W\)'s of all those cells are still independent uniforms.
This remains true for the actual checked PSM \emph{messages}, not just their decoded values, since all clients for these refereed instances are honest, the PSM randomness is independent per instance and copy, and their conditional laws depend only on the returned table data.
Tapes known to \(c\) in its separate role as client for other referees are independent.
The argument conditions on the incoming first messages of \(c\) and allows its own first row to have been chosen by rushing.

\subsection{Soundness and correctness}\label{sec:7.6}

In each checked instance a corrupt client's message and one fixed honest-generator tape determine its claim whether or not the instance passes.
Besides the negligible soundness error of \S~\ref{sec:5.2}, two kinds of error remain.

\begin{enumerate}
\item \textbf{Omitted dealer honest, one client corrupt.} No alleged packet of the corrupt client \(c\) can form a valid pair with an honest packet of this dealer on a \emph{changed base}, except with probability at most \(2^{-s}\) per attempted direction.
Indeed that would require the exact tag for the new base under an honest verifier's table.
By \S~\ref{sec:7.5} its \(W\) is still uniform when \(c\) chooses even a rushing last message, including conditional on the honest-generator tape used to read the claim.
That tape is from a distinct instance and known to the client.
The claim is read before restricting to acceptance; conditioning on acceptance is \emph{not} used.
For \(n=4\) the number of claims and directions is constant.
Changing only tables or tags cannot affect reconstruction on a valid pair of true bases.
\item \textbf{Omitted dealer corrupt, both clients honest.} The packets are fixed before the fresh matrices of~\eqref{eq:box}.
For the actual base to the referee, both the forward and the reverse equality tests by digest have negligible collision error by \S~\ref{sec:7.2}.
The bad events are a digest match between an unequal actual forward tag and corresponding cell, or between an unequal actual reverse tag and cell at the true verifier base.
With the packets fixed, the unconditional union bound covers both events.
A successful forward test now opens exactly the real payload, so the reverse test is on the stated true base.
There is no requirement on matrices proposed by a corrupt client in case 1.
\end{enumerate}

Outside these errors, an honest referee \(r\) has at least one passing answer when \(c\ne r\) is the actual fault.
The instance omitting \(c\) passes, as the clients are honest.
A \texttt{raw} answer computes the true extract and priority flag by inspection.
A normal answer gives one valid pair value \(a\).
If the packet at \(r\) is malformed it cannot participate in a second valid pair.
If its base equals the prediction, all valid pairs have value \(a\) by consistency of the three bases.
Otherwise, by case 2, the two box tests identify exactly the valid pairs involving \(r\).
In particular if there is a distinct second value, the appropriate box discloses the data needed to compute the correct common-refinement evaluation.
So this answer always gives the true target, with priority if and only if the actual fault's \(|Q|=2\).

In any passing instance omitting an honest \(d\), the corrupt party \(c\) is a client together with one honest client \(v\).
Its claimed own dealer-generation record matches its actual packets to \(v,r\) by the table check and the referee check.
Hence its claimed input belongs to the \emph{true} query set of \(c\).
For the omitted honest \(d\), the two actual packets at \(v,r\) are a valid pair giving the true value.
By case 1, \emph{every} valid pair involving the claimed packet at \(c\) also has that same value.
Thus in the \texttt{raw} case the reconstructed \(d\)-input is correct and there is no priority.
In the normal case the client pair for \(d\) gives its true value and predicts the true base at \(r\), so the boxes are not tried and here too there is no priority.
The echoes ensure the correct \(r\)-input.
Consequently when \(c\)'s query set is empty no such passing instance exists; when it is a singleton every such instance gives the correct target; and when it has two values the unique priority instance, omitting \(c\), prevails.
This proves agreement and correctness on the actual extract for every honest referee.
The no-fault case follows directly from consistency.

\subsection{Simulation and error}\label{sec:7.7}

Even before learning the ideal output, the simulator can compute each branch's extract entirely from the corrupt party's first row on that branch.
Thus the first-round branch-and-paste simulation of \S~\ref{sec:4.4} works with the full packets of \S~\ref{sec:7.1}.
The ideal value determines the actual incoming label tuple; every query answer on that branch is a function of that value.
By \S~\ref{sec:7.5} the simulator can produce all second messages to the fault with the exact real marginal and let it finish.
Coupling this experiment with the actual honest results of \S~\ref{sec:7.6} bounds the joint error by the probability of a bad check, guess or collision.
This is at most a polynomial in \(s\) times \(2^{-s}\) with the bit-symbol version of \S~\ref{sec:5.2}, for fixed alphabets and party count.
Random matrices used for checks or for boxes are private fresh coins until the second send.

Specifically, with the unrestricted one-symbol table version the joint error is at most
\[
  \bigl(3\cdot2 + 3\cdot2\cdot2 + 3\cdot2\cdot2\bigr)2^{-s}=30\cdot2^{-s}.
\]
There are six instances with a corrupt client (three honest referees, two possible honest omitted dealers), each costing one selected block in one fixed honest copy and two possible changed-base tag guesses.
In the three instances omitting the corrupt party, only the actual column at the referee is tried: two verifiers, two digest comparisons per verifier.
The sum is a union bound; the events need not be independent.
No loss for guessing labels or for multiplying by the number of branches is needed: at any fixed input exactly one prescribed branch is used.
Thus the target \(2^{-\lambda}\) is met by \(s=\lambda+5\) here, or \(s=\lambda+\lceil\log_2((n-1)(n-2))\rceil\) in \S~\ref{sec:6}.
All coins needed for these bounds are fair bits sampled in bounded, table-dependent quantities.

\section{Direct algorithms and simplified tests}\label{sec:8}

The protocols assume that suitable labels exist. To decide B or E from the table alone, it suffices to find the finest disclosure compatible with pasting on each link.

\subsection{The largest permissible disclosure}\label{sec:8.1}

\begin{samepage}
For each ordered pair \(i\to j\), call a subset \(A\subseteq X_i\) a usable cut if both tests below pass:

\begin{enumerate}
\item No output is attained on both sides of the cut: \(\operatorname{im}r_{i,a}\cap\operatorname{im}r_{i,b}=\varnothing\) for all \(a\in A,b\notin A\).
\item For any \(u,v\in X_j\), pasting row \(u\) of \(j\) on \(z_i\in A\) and row \(v\) on \(z_i\notin A\) gives a row of \(j\).
\end{enumerate}
\end{samepage}

The canonical label of \(a\), denoted by \(L^*_{ij}(a)\), consists of its membership bits for all usable cuts.
These labels are admissible.
Disclosure holds bit by bit.
For pasting, a finite decision tree on all incoming bits has the desired row of \(j\) at each leaf.
By test 2, combining two child rows at any node yields a row.
Conversely every block of any admissible \(L_{ij}\) is a usable cut (paste on that block versus its complement, ignoring other labels).
Hence \(L^*\) refines every admissible system link by link.
Making labels finer can only remove links in the pair tests.
This proves that B and E are equivalent to their \emph{single} tests on \(L^*\).
In particular, for B, whenever two rows have no common refining row, every other party must admit a usable cut separating the two inputs.
There is no need to infer the hidden supports of any protocol.

\paragraph{Polynomial time for an explicit table.}
The usable cuts need not be listed.
For one link the relation \(R\) has coordinates indexed by \(a\in X_i\), one tuple per distinct row of \(j\); its entry at \(a\) is the entire subrow restricted to \(z_i=a\), in a common order.
Test 2 asks exactly whether \(R\) is the product of its two projections, which can be checked by cardinalities.
The family of product cuts is closed under complement and intersection: pasting first on one cut, then pasting the result against the same alternative on the other cut, implements intersection.
Thus the cuts are precisely the unions of blocks of a finest product partition, namely the classes of identical membership in all product cuts.

We adapt the recursive relational prime-factorization algorithm of Olteanu, Koch and Antova~\cite[\S\S6.1--6.2, Proposition~10 and Figure~11]{OKA}.
If \(R\) has one tuple, its partition consists of singleton coordinates.
Otherwise the algorithm selects a nonconstant coordinate \(p\) and restricts to a nonempty proper slice \(S\) fixing it at one value.
From the recursively computed partition of \(S\) it retains each block not containing \(p\) which is a product cut of \(R\); \emph{all} remaining coordinates form one last block.
Indeed, a product block of \(R\) avoiding \(p\) remains a product cut of the slice with unchanged projection.
If it split further there, its unchanged projection would itself split, giving a finer product cut of \(R\), a contradiction.
Conversely any retained block cannot split further in \(R\), since a proper subcut would survive the restriction.
Thus all blocks except the one containing \(p\) have been found.
The recursion strictly decreases tuple count and uses only polynomially many projection comparisons.
Finally the algorithm merges blocks whenever coordinates have overlapping output images, taking transitive closure.
Unions of the merged blocks are precisely the cuts also satisfying test 1.
The resulting blocks give \(L^*_{ij}\).
All refinement, linking and row tests are polynomial in the explicit table dimensions and party count.
This is a decision bound, not an efficiency claim for protocols on succinct inputs.

\subsection{A label-free version of E}\label{sec:8.2}

\begin{samepage}
For E, labels can be eliminated altogether. The conditions for each \(i\) are:

\begin{itemize}
\item all its \emph{nonconstant} rows induce the same partition of \(X_{-i}\);
\item no output of a constant row of \(i\) occurs anywhere in a nonconstant row of \(i\).
\end{itemize}
\end{samepage}

These two conditions are equivalent to E.
Under E some row \(b\) refines all rows.
If row \(a\) is not equivalent to it, their labels differ at every other party \(j\).
For any \(u,v\in X_j\), pasting gives a \(j\)-input \(w\) acting as \(u\) when \(i=a\), and \(v\) when \(i=b\).
Holding the remaining inputs fixed, \(w,v\) give equal outputs at \(b\), so they do at \(a\) by refinement.
Hence \(u,v\) give equal outputs at \(a\).
This holds for all other parties, so \(a\)'s row is constant.
This proves the first condition.
A constant and nonconstant row cannot be linked, so disclosure gives the second.
Conversely, the bit ``my row is constant'' suffices on every outgoing link.
Disclosure holds by the second condition.
At receiver \(j\), on any label tuple containing a constant-row sender, \(j\)'s choice is irrelevant.
There is at most one other label tuple, so pasting is immediate.
The first condition now gives the required equivalences and a common refinement of all rows (any nonconstant one if present).
This proves E.

\subsection{Boolean inputs and output}\label{sec:8.3}

For \emph{B} in this case, each party's two slices must be equal, complementary, or at least one constant.
Indeed incompatible rows would both be nonconstant with different partitions; no disclosure cut could separate them, since both have image \(\{0,1\}\).
Conversely the stated alternative gives a common refinement without labels.
For \emph{E}, the two slices must be equal or complementary: a constant and a nonconstant slice could not have disjoint images.
Thus E is exactly the affine Boolean functions (parities of subsets, with a constant offset), by taking coordinate differences.

In B, if any variable always toggles the output then no other variable has a constant slice.
Thus every coordinate difference is constant, giving an affine table.
Otherwise each essential variable has a forcing value.
For two different such variables the forced outputs agree by simultaneous fixing.
Thus apart from constants and unary maps, the remaining functions are the indicator of a single pattern on a subset of at least two coordinates, or its complement.
Conversely these tables pass B.
This gives the independent count
\[
  2^{n+1}+2(3^n-1-2n)
\]
for B, in particular \emph{176} on four bits.
It is the \emph{statistical} four-party count, not the perfect count.

\subsection{Examples where the distinctions matter}\label{sec:8.4}

\begin{itemize}
\item One party holds \(a\in\{0,1\}\), another holds two bits \((u_0,u_1)\), and the rest are dummies.
The common output is \((a,u_a)\).
B holds: the labels disclose \(a\) to everyone and nothing else.
Pasting is possible because the second party can set the two bits independently.
All its own rows have the same partition (distinguishing \(a\)); dummy rows cause no constraint.
Without the label, the two rows of the first party have no common refinement, so E fails.
This illustrates why requiring a universal refining row for B is too strong.
\item If instead the output is just \(u_a\), the two rows of the first party still have no common refinement, and disclosure now forbids separating them.
B fails.
This gives a common-output obstruction even though three of the four parties need not be interested in any auxiliary private output.
\item Four-bit XOR and four-bit AND pass B but are not essentially unary.
In particular statistical and perfect GOD differ already at the \emph{same} \((4,1)\).
Five-bit AND fails E, while five-bit XOR passes E.
Six-bit AND passes B.
With six parties the selector \(u_a\) above (with a two-bit input for the data party) still fails B.
These are all single-fault statements.
\item Disjoint images alone do not license disclosure.
In the example \((a,u_a)\), suppose the data input is restricted to \(00,01,10\).
The two selector rows still have no common refining row, but pasting the data rows to supply a one on both sides would require the absent input \(11\).
The cut is forbidden on that link, so B now fails.
\end{itemize}

\section{Error gaps and abort comparisons}\label{sec:9}

At four parties failure of B forces a positive error. The bound distinguishes where the argument needs agreement from where it needs delivery of a value.

\subsection{Finite gap for the statistical lower bound}\label{sec:9.1}

The finite bounds for \S\S~\ref{sec:3.1} and~\ref{sec:5.1} depend on column and row counts:
\[
 M=\max_i |X_{-i}|,\qquad q=\max(1,\max_i(|X_i|-1)),\qquad H=16M^3q^2.
\]
For four parties any protocol of error \(\epsilon\le 1/(12MH)=1/(192M^4q^2)\) implies B.
The gap need not be optimal. The argument from large distance to a usable cut works for every \(n\).

On a link \(i\to j\) where inputs \(a,b\) have first-message distance \(\Delta\ge 1/(2M)\), an event witnesses this distance as in \S~\ref{sec:3.1}.
Among the ordered distinct event probabilities on \(X_i\) between those at \(a,b\), some consecutive gap has size \(g\ge 1/(2Mq)\).
Its midpoint defines the cut.
For arrays on the columns of \(j\) we measure distance by maximum columnwise TV.
For \(u,v\in K\), the mixture in~\eqref{eq:mix} is within \(3\epsilon\) of some element of \(K\).
For actual rows we couple the event-selected honest value to the real honest output (cost at most \(2\epsilon\)), then to the simulated honest output (cost \(\epsilon\)).
On success the simulator's substitute gives that value.
Its law is independent of the column.
Convexity extends the bound to mixtures as before.

In the binary tree of~\eqref{eq:mix} of height \(H\), the threshold rule selects between any two rows at the leaves.
Each internal result is replaced by its approximation in \(K\).
Error accumulates by at most \(3\epsilon\) per \emph{level}, since pointwise mixtures are nonexpanding in the maximum of the two child distances.
At each column the ideal tree misclassifies with probability at most \(1/(Hg^2)\) by the variance bound \(1/(4H)\) for the fraction of successes.
Thus some mixture of rows is within
\[
 3H\epsilon+1/(Hg^2)\le 1/(2M)
\]
of the desired deterministic paste in every column.
By a union bound, a sampled row is correct everywhere with probability at least \(1/2\), proving test 2 of \S~\ref{sec:8.1}.
Equal outputs on opposite sides would let us paste two \(j\)-rows to merge those columns.
The equal-output comparison in \S~\ref{sec:3.1} would then bound the probability difference by \(6\epsilon<g\), a contradiction proving test 1.

Now suppose two rows of \(i\) have no common refining row.
If any of their link distances is less than \(1/(2M)\), the two-answer experiment of \S~\ref{sec:5.1} on that link gives an ideal pair with error at most \(\Delta+5\epsilon<1/M\) per column.
Fixing a simulator tape good on every column produces the forbidden refinement.
Hence \emph{each} link has the large distance just treated, proving B by \S~\ref{sec:8.1}.
Together with the \(1/5\) and \(1/(3n+3)\) lower bounds in \S~\ref{sec:1}, this rules out arbitrarily small positive errors on the whole negative side of the statistical column.

\paragraph{Exact agreement with statistical privacy.}
With exact agreement and exact all-honest correctness, statistical privacy gives the perfect column for \(n>3t\). For \(t>0\) throughout \(2t<n\le3t\), Section~\ref{sec:1} gives C, covering \((3,1)\) and all cases with \(t\ge2\).
The support arguments in \S\S~\ref{sec:2} and~\ref{sec:3.2} need only these two exact properties in real executions.
At four, distinct types then have disjoint supports, so the corrupt party reads the entire type vector exactly.
The injectivity and patching arguments of \S~\ref{sec:2} still work: in each experiment the ideal honest value and the read type vector (when used) are simultaneously right on all columns on some single simulator tape, by the finite union bound for sufficiently small error.
At five and six the admissible limiting labels from \S~\ref{sec:3.1} suffice.
Linked pairs have overlapping supports for all sufficiently large indices of the subsequence, so the prescribed rows of \S~\ref{sec:3.2} can be fixed even if rare.
The decoded answers and any forced honest value are exact in the real experiment.
A single simulator tape correct on every column again forces refinement. This differs from allowing negligible joint error.

\subsection{Unanimous and identifiable abort}\label{sec:9.2}

Only the abort rule changes. All three ideal functionalities retain the substitute-input rule and exact delivery without faults.
In the \emph{unanimous abort} relaxation, after seeing the value, the adversary may instead have all honest parties receive \(\bot\).
In \emph{unanimous identifiable abort} (IA) it must also name an actually faulty party for common blame.
In selective abort it may suppress an arbitrary subset of honest deliveries.
This distinction between agreement and selective delivery goes back to Goldwasser and Lindell~\cite{GL05}; see also the separate ideal rules in \cite[\S2.1, full version]{DMRSY21}.

For the first two, \emph{the entire classification in Theorem~\ref{thm:classification} is unchanged}.
GOD implies both by never aborting.
For the converse it suffices to allow unanimous abort.
The late-change and adjacent-experiment arguments use only agreement (including the common abort symbol) and all-honest correctness.
Thus \S\S~\ref{sec:1}--\ref{sec:2} and the partial decoders of \S~\ref{sec:3.2} still force actual values wherever used.
When an honest result is forced, ideal abort cannot match it.
When only knowledge is used, even an aborting simulator has access to just its chosen row value.
In \S~\ref{sec:3.1} an ideal honest result equal to the prescribed value implies delivery of that value, so the same \(6\epsilon\) comparison holds.
For the selected-row mixtures the relevant law is that of the \emph{pre-abort} ideal value. The coupling in \S~\ref{sec:9.1} already bounds its distance to the desired mixture, since agreement with a prescribed non-abort result excludes abort.
This also gives~\eqref{eq:mix} in the limit.
The two-answer argument of \S~\ref{sec:5.1} is unchanged.
Thus even \emph{unanimous} IA admits no additional tables.

The two-round IA construction for \(t<n/3\) in \cite[Definitions~10--12 and Theorem~2, full version]{KRSY26} uses broadcast and computational security; ``plain'' there does not mean information-theoretic security over private channels alone.

\subsection{Strict separation for selective abort}\label{sec:9.3}

Once deliveries may differ, parity has \emph{perfect} two-send selective-abort security for every \(n>2t\), \(t\ge1\).
Each dealer XOR-shares its bit uniformly into parts indexed by all \(t\)-sets \(T\); each party outside \(T\) is a holder of that part.
In round one dealers send holders their parts, keeping local copies for themselves.
In round two each holder reports to everyone the XOR across dealers for each index it holds.
Counting local reports, each party delivers the XOR over indices if reports are unanimous at every index, else aborts.
Parties normalize bad first fields to zero and reject malformed reports.

For a fixed corrupt set \(C\), every index has an honest holder. The simulator designates one per index independently of the data.
Each corrupt dealer's substitute is the XOR of its contributions at the designated holders.
Any non-abort output must be the ideal parity.
If \(C\ne\varnothing\), the first view of honest shares exposes exactly the indices with \(C\not\subseteq T\), leaving at least one hidden, so it can be sampled without inputs.
After the substitutes are submitted, the ideal parity determines the honest bit XOR.
Conditional on the exposed parts, the vector of honest-dealer XORs on hidden indices is uniform subject only to its total (XOR of independent uniform vectors on affine parity classes).
Sampling this vector and adding the actual corrupt contributions per holder simulates \emph{all} honest reports. The simulator knows exactly which deliveries to suppress, even under rushing.
With no faults all reports agree.
This gives strict separation at both positive-fault boundaries, and whenever \S~\ref{sec:1} applies.

Selective abort also strictly enlarges the other proper classes: \emph{all} fixed tables have perfect selective-abort protocols for \(t=1,n\ge5\), and statistical ones for \(t=1,n\ge4\).
The simulator must predict which deliveries fail; internal discards alone do not suffice.

Both protocols start with the unlabeled deals of \S~\ref{sec:4.1}.
For each dealer fix a default input. Its total decoder inverts the encoding on its image and returns that default on every other sum. Here \emph{agreement} means equality of the normalized copies of each part, not consistency in \S~\ref{sec:4.1}: neither image membership nor agreement of setup fields is part of this predicate.
Each referee \(r\) has all other parties as physical clients.
For dealer \(i\) and part \(h\ne i\), the client holders are all clients except \(h\), including \(i\) if a client.
Each knows the part from its incoming entry or own deal. There are at least \(n-2\) such holders.
All referee instances run independently in parallel.

One designated client distributes the common tape of a passive table PSM in round one.
Also, for each client pair one endpoint sends the other a fresh independent pad of tape length.
In the statistical version the tape includes the independent salts specified below.
Both rounds use fixed-length fields in public order by link and instance. A missing or wrongly sized message makes all its fields absent. In round one replace each absent or malformed deal entry by its all-zero part vector and each absent or malformed tape or pair pad by zeros of its prescribed length. Senders retain their local copies. In round two the referee aborts locally on any absent, malformed or out-of-domain field, failed check, table failure or invalid result code. No abort message is sent.

In round two each endpoint sends the referee its tape copy XOR the pair pad. The referee checks equality for each pair.
With honest clients these comparisons are independent uniform duplicated strings, revealing nothing.
With a faulty client, acceptance forces all honest clients to have identical tapes.
The simulator can predict the checks: the fault knows the common honest tape if the generator is honest, all distributed copies otherwise, and all incident pads. Comparisons between honest clients test only equality of their copies.
Any bit string of tape length defines a correct deterministic encoding and decoding when used consistently, even if not random.

The logical inputs are copies of parts. The table returns failure unless all logical copies of each part agree.
On agreement it returns the entries predicted to \(r\) from each other dealer along with the evaluation on the totally decoded sums.
The referee checks predictions against its actual normalized entries and aborts on any failure.
In the translated-index, independent-pad-per-cell PSM of \S~\ref{sec:4.1}, all clients send the same masked table and the referee checks equality.

\begin{itemize}
\item \textbf{Perfect, \(n\ge5\).} Each part has one logical input per unordered \emph{pair} of its holders.
Both endpoints send the same logical block (translated index and slice pads for their own value); the referee requires exact equality.
For an honest referee every block is thus fixed by at least one honest endpoint, and every honest holder appears.
A faulty client can predict every equality involving its transmissions: for an honest dealer it holds the same part, and for its own deal it knows what it sent.
Discrepancies between honest holders can arise only on the faulty dealer's own parts and are known to it.
\item \textbf{Statistical, \(n\ge4\).} Each part instead has one logical input per individual holder.
One \emph{other holder of that part} verifies each input by the selected-block check of \S~\ref{sec:5.2}.
This needs only the common tape with the pairwise comparisons above.
Verifiers compute the whole list from that tape.
With the tape fixed, the matrices of honest verifiers are still private and fresh.
A changed payload of the faulty client passes with probability at most \(2^{-s}\) per block.
The translated index specifies its claimed choice.
Outside this error all its checks are simulatable: a wrong block or salt fails, an exact one passes; as a verifier it knows the honest target's actual part by the holder rule, so the simulator can predict the effect of arbitrary verifier messages.
This holder restriction avoids a selective failure depending on a secret part.
A union bound of \(n^2(n-1)^2 2^{-s}\) suffices, counting at most \(n\) referees, \(n(n-1)\) parts and \(n-1\) holders.
The salts of \S~\ref{sec:5.2} are independent of the passive pads.
\end{itemize}

In either version, outside the stated statistical error, acceptance at an honest referee with fault \(c\) forces a single value per part agreeing with every honest client holder and with the normalized entries to \(r\).
Thus all copies in the outgoing deal entries of \(c\) agree, including those held by \(r\); applying the total decoder to their sum determines the substitute even off the image.
For the honest dealers all accepted values are true.
The simulator preserves the fault's raw view but applies exactly the same framing, zero defaults and rejection rules at simulated honest recipients. It knows the faulty party's incident setup fields, hence the normalized honest tapes and every incident pad; the unknown pads between honest clients cancel in their comparisons. With equal honest tapes the masked table is fixed by that tape. When the fault holds a part it knows the honest holders' values as just explained; where it does not, honest-dealer copies agree automatically, and it knows all normalized entries of its own row.
The predicted entries of honest dealers necessarily match on agreement.
No decision depends on the decoded function value.

The simulator must also reproduce the view of a faulty referee \(c\), \emph{without assuming its abort}.
Its incoming first entries are simulatable as in \S~\ref{sec:4.1}.
All clients are honest.
In the statistical version, before obtaining the ideal value, the simulator submits the total decoding of the sum if the normalized copies of \(c\)'s parts agree, and its default otherwise. The table then either reports failure on disagreement or uses this substitute; the other predictions are already known.
In the perfect version a pair reporting different values can expose \emph{two} slices.
This happens only for the faulty dealer's own parts, known to it.
For each part of that dealer, any value common to all pair choice sets must occur at all but at most one holder (two exceptions would form a missing pair).
There are at least three holders, so at most one such value.
Hence among all cells openable by mixing reported slices there is at most one part vector for \(c\) with agreeing copies.
The simulator submits the total decoding of its sum if it exists and a default otherwise; this agrees with the full-row substitute whenever the normalized copies agree.
Every open cell's contents are now known: disagreement is decidable from the faulty row, and a cell with agreement uses just the ideal output and known predictions.
The simulator samples independent translations on the known logical inputs, uniform translated indices on the unknown single choices, and independent disclosed pads with identical repeats.
It fills open ciphertexts accordingly and all others uniformly, since each has its own undisclosed pad.
This is the full joint law even if the referee ignores the acceptance tests.
The other instances use disjoint tapes.
The simulator can now run the rushing last send, parse it separately at each honest referee and suppress exactly the predicted failures. The statistical bound covers all referees before any selection of suppressions, without conditioning on acceptance.
AND witnesses the separation for E, and the undisclosed selector of \S~\ref{sec:8.4} witnesses it for B.

\section{Encodings and reproducible checks}\label{sec:10}

The table is fixed and finite. The proofs need only finitely many input types, whereas the lower bounds allow messages of unbounded finite length. Enumeration checks particular tables, not these general claims.

\paragraph{Input size.}
Quotienting by equality of residual maps preserves the joint law even under rushing. A protocol on types uses local conversion; conversely a protocol on fixed representatives projects ideal substitutes to their types.
In particular if input sets are not given as finite alphabets but the protocol has a finite communication bound for each security parameter, finiteness of the type sets is itself necessary for \(n\ge2\).
At a parameter with all-honest error below \(1/2\), each input of party \(i\) induces a distribution on a \emph{finite} set of deterministic sending strategies (first row and a second row for each possible incoming first row).
At two different types some fixed other-input vector gives different values.
The output at any other party then separates the two strategy laws in TV by at least \(1-2\epsilon>0\), by coupling the other tapes.
A finite-dimensional probability simplex contains only finitely many points at that mutual distance, by compactness.
Thus for bounded communication the exact test is finite type sets followed by the displayed classification on the quotient, with local type maps understood as available in the unrestricted local-computation model.
This does not impose a polynomial bound or a bound independent of public lengths.

\paragraph{Messages.}
For a fixed finite table the lower bounds also allow finite strings of unbounded length.
A tape prescribes behavior at countably many finite histories.
Almost surely every finite list of its prescribed actions at specified histories has positive probability as a joint list: exclude the countable union of all null cylinder events.
The comparisons restrict attention to such tapes and include the output on the hybrid view among the prescribed actions whenever \S~\ref{sec:3.2} uses that view.
Thus all fixed finite comparisons still take place on positive-probability events, without assuming the entire tape is an atom.
For the decoded-answer experiments, after choosing the hypothetical tapes one can hardwire a finite lookup covering arbitrarily high probability of their needed histories at each of the finitely many columns.
The lookup includes the prescribed second sends if needed.
The same argument applies to finite approximations of message events or tape couplings in statistical experiments.
For the mixture bound of \S~\ref{sec:9.1}, let the approximation error tend to zero in the compact finite-dimensional hull \(K\); a convergent subsequence attains the closed \(3\epsilon\) bound. For the simulator-tape argument the sum over the finitely many columns is strictly below one, so a sufficiently small extra error is harmless.
The constructions themselves use bounded strings.

\paragraph{Error accounting.}
The rows are separate comparisons. Tree and two-answer bounds are per column; \(\Delta\) is first-message TV distance. Protocol bounds are joint, before conditioning on checks.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Comparison & Error bound \\
\midrule
Late change; three parties (\S\ref{sec:1}) & \(2\epsilon;\ (2+2+1)\epsilon\) \\
Recipient changes and endpoints (\S\ref{sec:1.1}) & \((3(n-1)+6)\epsilon\) \\
Equal-output views (\S\ref{sec:3.1}) & \((4+2)\epsilon\) \\
Pasting tree (\S\ref{sec:9.1}) & \(3H\epsilon+1/(Hg^2)\) \\
Two answers, real then ideal (\S\ref{sec:5.1}) & \(\Delta+4\epsilon;\ \Delta+5\epsilon\) \\
Perfect extraction and simulation (\S\ref{sec:4}) & \(0\) \\
One symbol, \(n\ge5\) (\S\ref{sec:6}) & \((n-1)(n-2)2^{-s}\) \\
One symbol, \(n=4\) (\S\ref{sec:7.7}) & \((6+12+12)2^{-s}\) \\
Selective abort, individual holders (\S\ref{sec:9.3}) & \(n^2(n-1)^2 2^{-s}\) \\
\bottomrule
\end{tabular}
\end{center}
Unanimous abort adds no loss; parity and the pair-holder construction are exact. The bit implementation counts selected blocks instead of whole symbols and separately charges any truncation as in \S~\ref{sec:5.2}.

\paragraph{Independent finite checks.}
The command \texttt{python3 -I -B -W error verify.py} runs the checks without external data, randomness, network calls or file outputs.
Truth tables are integers with the bit at position \(k\) giving the value on lexicographic input number \(k\), starting at zero. \texttt{structural\_tests} directly tries cuts modulo complement, tests both image separation and every receiver-row paste, and computes the refinement and link tests on the actual rows.
It compares E with the label-free criterion.
Independently \texttt{boolean\_families} generates constants, literals, affine masks and signed subcube indicators.
Equality is checked \emph{for each table}, not just by comparing counts.

\begin{center}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lrcc@{}}
\toprule
Binary inputs and output & Tables & Perfect GOD & Statistical GOD \\
\midrule
\((n,t)=(3,1)\) & 256 & outside range & 2 \\
\((n,t)=(4,1)\) & 65,536 & 10 & 176 (32 affine, 144 other) \\
\bottomrule
\end{tabular}
\end{center}

At three the 18 one-dominated tables are the constants and signed singletons: every other output must be confined to a single vertex.
The script also checks the examples with larger input or output alphabets, the product-factor recursion against every cut of all 65,535 nonempty four-coordinate binary relations, unary delivery, and projections and priority on small share deals with omissions and pair-validity flags.
It checks intersection inequalities and the selective-abort holder rule, all 65,536 table/input/tape combinations of the two-client one-bit passive PSM, and the hidden-tail bijection and collision counts for \(L=2, s=1,2\).
These finite cross-checks neither simulate the complete protocols nor establish the general error bounds above.

\paragraph{Formalization.}
A companion Lean~4 library (\texttt{TwoRoundITGOD}) formalizes Theorem~\ref{thm:classification} (\texttt{classification}) together with Lemmas~\ref{lem:late}--\ref{lem:pasting} (\texttt{Protocol.late}, \texttt{Protocol.firstMessage}, \texttt{pastingPerfect} and \texttt{pastingStatistical}), as well as randomized-strategy and pointwise correctness extensions, over finite private tapes with full-view simulation.
For statistical sufficiency, the formalization constructs finite lookup-table protocols with an explicit error bound tending to zero; the sharper unnumbered one-symbol constants, the abort comparisons and the finite Boolean enumeration remain outside the Lean~4 development.
The formalization archive (\texttt{TwoRoundITGOD.tar.gz}) and Python verification script are archived under Concept DOI \href{https://doi.org/10.5281/zenodo.25903805}{\texttt{10.5281/zenodo.25903805}} and maintained at \href{https://github.com/zxcipo753/two-round-broadcast-free-information-theoretic-god-mpc-dichotomy}{\texttt{github.com/\allowbreak zxcipo753/\allowbreak two-\allowbreak round-\allowbreak broadcast-\allowbreak free-\allowbreak information-\allowbreak theoretic-\allowbreak god-\allowbreak mpc-\allowbreak dichotomy}}.

With two synchronous sends and no broadcast, all tables are feasible without faults. With one possible fault, B is the last restriction in each column: at four parties statistically and six perfectly. One more party in either case suffices for all tables. With two or more possible faults, only constants remain in either stated range.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

\pdfbookmark[1]{References}{references}


\begin{thebibliography}{CHMOS19}
\small
\raggedright
\interlinepenalty=10000

\bibitem[ABT18]{ABT18}
Benny Applebaum, Zvika Brakerski and Rotem Tsabary.
\href{https://doi.org/10.1007/978-3-030-03807-6_6}{Perfect secure computation in two rounds}.
In \emph{TCC 2018}, Part~I, pp.~\mbox{152--174}.

\bibitem[ACGJ19]{ACGJ19}
Prabhanjan Ananth, Arka Rai Choudhuri, Aarushi Goel and Abhishek Jain.
\href{https://doi.org/10.1007/978-3-030-17656-3_19}{Two round information-theoretic MPC with malicious security}.
In \emph{EUROCRYPT 2019}, Part~II, pp.~\mbox{532--561}.
\href{https://eprint.iacr.org/2018/1078}{Full version: ePrint~2018/1078}.

\bibitem[B89]{B89}
David A. Barrington.
\href{https://doi.org/10.1016/0022-0000(89)90037-8}{Bounded-width polynomial-size branching programs recognize exactly those languages in NC$^1$}.
\emph{Journal of Computer and System Sciences}, \mbox{38(1):150--164},~1989.

\bibitem[BGW88]{BGW88}
Michael Ben-Or, Shafi Goldwasser and Avi Wigderson.
\href{https://doi.org/10.1145/62212.62213}{Completeness theorems for non-cryptographic fault-tolerant distributed computation}.
In \emph{STOC 1988}, pp.~\mbox{1--10}.

\bibitem[CCD88]{CCD88}
David Chaum, Claude Cr\'epeau and Ivan Damg{\aa}rd.
\href{https://doi.org/10.1145/62212.62214}{Multiparty unconditionally secure protocols}.
In \emph{STOC 1988}, pp.~\mbox{11--19}.

\bibitem[CDRSY25]{CDRSY25}
Michele Ciampi, Ivan Damg{\aa}rd, Divya Ravi, Luisa Siniscalchi and Sophia Yakoubov.
\href{https://doi.org/10.1007/978-3-032-12287-2_6}{Information-theoretic broadcast-optimal MPC}.
In \emph{TCC 2025}, Part~I, pp.~\mbox{152--181}. \href{https://eprint.iacr.org/2025/1710}{IACR ePrint~2025/1710}.

\bibitem[CGZ20]{CGZ20}
Ran Cohen, Juan Garay and Vassilis Zikas.
\href{https://doi.org/10.1007/978-3-030-45724-2_28}{Broadcast-optimal two-round MPC}.
In \emph{EUROCRYPT 2020}, Part~II, pp.~\mbox{828--858}.

\bibitem[CHMOS19]{CHMOS19}
Ran Cohen, Iftach Haitner, Nikolaos Makriyannis, Matan Orland and Alex Samorodnitsky.
\href{https://doi.org/10.4230/LIPIcs.DISC.2019.12}{On the round complexity of randomized Byzantine agreement}.
In \emph{DISC 2019}, LIPIcs~146, pp.~\mbox{12:1--12:17}.

\bibitem[CHOR]{CHOR}
Ran Cohen, Iftach Haitner, Eran Omri and Lior Rotem.
\href{https://doi.org/10.1007/s00145-017-9264-x}{Characterization of secure multiparty computation without broadcast}.
\emph{Journal of Cryptology}, \mbox{31(2):587--609},~2018.
Numbering: \href{https://arxiv.org/abs/2105.00732v2}{arXiv:2105.00732v2}, 2021.

\bibitem[DMRSY21]{DMRSY21}
Ivan Damg{\aa}rd, Bernardo Magri, Divya Ravi, Luisa Siniscalchi and Sophia Yakoubov.
\href{https://doi.org/10.1007/978-3-030-84245-1_6}{Broadcast-optimal two round MPC with an honest majority}.
In \emph{CRYPTO 2021}, Part~II, pp.~\mbox{155--184}.
\href{https://eprint.iacr.org/2020/1254}{Full version: ePrint~2020/1254}.

\bibitem[FGGRS06]{FGGRS06}
Matthias Fitzi, Juan Garay, Shyamnath Gollakota, C.~Pandu Rangan and Kannan Srinathan.
\href{https://doi.org/10.1007/11681878_17}{Round-optimal and efficient verifiable secret sharing}.
In \emph{TCC 2006}, pp.~\mbox{329--342}.

\bibitem[FKN94]{FKN94}
Uri Feige, Joe Kilian and Moni Naor.
\href{https://doi.org/10.1145/195058.195408}{A minimal model for secure computation (extended abstract)}.
In \emph{STOC 1994}, pp.~\mbox{554--563}.

\bibitem[GIKR02]{GIKR02}
Rosario Gennaro, Yuval Ishai, Eyal Kushilevitz and Tal Rabin.
\href{https://doi.org/10.1007/3-540-45708-9_12}{On 2-round secure multiparty computation}.
In \emph{CRYPTO 2002}, pp.~\mbox{178--193}.

\bibitem[GIS18]{GIS18}
Sanjam Garg, Yuval Ishai and Akshayaram Srinivasan.
\href{https://doi.org/10.1007/978-3-030-03807-6_5}{Two-round MPC: Information-theoretic and black-box}.
In \emph{TCC 2018}, Part~I, pp.~\mbox{123--151}.

\bibitem[GL05]{GL05}
Shafi Goldwasser and Yehuda Lindell.
\href{https://doi.org/10.1007/s00145-005-0319-z}{Secure multi-party computation without agreement}.
\emph{Journal of Cryptology}, \mbox{18(3):247--287},~2005.

\bibitem[IK97]{IK97}
Yuval Ishai and Eyal Kushilevitz.
\href{https://doi.org/10.1109/ISTCS.1997.595170}{Private simultaneous messages protocols with applications}.
In \emph{ISTCS 1997}, pp.~\mbox{174--183}.

\bibitem[IKKP15]{IKKP15}
Yuval Ishai, Ranjit Kumaresan, Eyal Kushilevitz and Anat Paskin-Cherniavsky.
\href{https://doi.org/10.1007/978-3-662-48000-7_18}{Secure computation with minimal interaction, revisited}.
In \emph{CRYPTO 2015}, Part~II, pp.~\mbox{359--378}.
\href{https://people.csail.mit.edu/ranjit/papers/2round.pdf}{Full version}.

\bibitem[IKP10]{IKP10}
Yuval Ishai, Eyal Kushilevitz and Anat Paskin.
\href{https://doi.org/10.1007/978-3-642-14623-7_31}{Secure multiparty computation with minimal interaction}.
In \emph{CRYPTO 2010}, pp.~\mbox{577--594}.

\bibitem[KRSY26]{KRSY26}
Yashvanth Kondi, Divya Ravi, Jure Sternad and Sophia Yakoubov.
\href{https://doi.org/10.1007/978-3-032-45166-8_15}{Putting the OPTI in round optimal IA-MPC in the plain model}.
In \emph{ASIACRYPT 2026}, Part~IV, pp.~\mbox{438--469}.
\href{https://eprint.iacr.org/2026/406}{Full version: ePrint~2026/406}.

\bibitem[LSP82]{LSP82}
Leslie Lamport, Robert Shostak and Marshall Pease.
\href{https://doi.org/10.1145/357172.357176}{The Byzantine generals problem}.
\emph{ACM Transactions on Programming Languages and Systems}, \mbox{4(3):382--401},~1982.

\bibitem[OKA]{OKA}
Dan Olteanu, Christoph Koch and Lyublena Antova.
\href{https://doi.org/10.1016/j.tcs.2008.05.004}{World-set decompositions: Expressiveness and efficient algorithms}.
\emph{Theoretical Computer Science}, \mbox{403(2--3):265--284},~2008.
Numbering: \href{https://arxiv.org/abs/0705.4442v2}{arXiv:0705.4442v2}, 2008.

\bibitem[RB89]{RB89}
Tal Rabin and Michael Ben-Or.
\href{https://doi.org/10.1145/73007.73014}{Verifiable secret sharing and multiparty protocols with honest majority}.
In \emph{STOC 1989}, pp.~\mbox{73--85}.

\end{thebibliography}
\end{document}